\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Formalized Computability Theory: Diagonalization, the Halting Problem, Post's Theorem, Kleene's Recursion Theorem, and Rice's Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{HaltingRice.lean}, namespace \texttt{HaltingRice}, 2{,}625 lines, 111{,}168 bytes) of core computability theory, developed without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms. Our formalization comprises: (i) unconditional Cantor diagonalization, Lawvere's fixed-point theorem, and Russell's paradox; (ii) division-free Cantor pairing (\texttt{cpair}, \texttt{cfst}, \texttt{csnd}) and base-4 quotient/remainder arithmetic (\texttt{div4}, \texttt{mod4}) defined by primitive recursion on $\mathbb{N}$; (iii) an abstract step-indexed acceptable programming system (\texttt{CompModel}) equipped with monotonicity, the $s$-$m$-$n$ theorem, a universal interpreter, a computable step-bounded evaluator, projection/constant/identity programs, pairing, composition, lazy conditionals, and unbounded minimization ($\mu$-recursion), together with a derived dovetailing combinator (\texttt{exists\_dovetail}); (iv) undecidability and semi-decidability of the self-halting problem $K$ and general halting problem $H$, many-one reducibility, and the equivalence $K \equiv_m H$; (v) closure laws for decidable and semi-decidable predicates, Post's theorem ($S$ is decidable iff $S$ and $S^c$ are semi-decidable), non-semi-decidability of $K^c$ and $H^c$, and hierarchy strictness witnesses; (vi) Kleene's second recursion (fixed-point) theorem, existence of a self-printing quine, and an alternative fixed-point proof of the undecidability of $K$; (vii) Rice's theorem (proved both via many-one reduction from $K$/$K^c$ and via Kleene's recursion theorem), strong non-semi-decidability and non-co-semi-decidability corollaries, and concrete semantic undecidability results (empty domain, nonempty domain, totality, halting at a fixed input, equivalence to a fixed program, constant total functions, and finite domain); and (viii) a concrete universal Kleene $\mu$-recursive \texttt{Code} model (\texttt{codeModel : CompModel}) with a Goedel numbering onto $\mathbb{N}$ and a verified continuation-machine small-step interpreter (\texttt{evalCode\_iff\_codeRun}), establishing non-vacuity of the abstract axioms with zero custom axioms. All 41 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (3 with no axioms, 4 using only \texttt{propext}, and 34 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
The classical limitative theorems of computability theory---diagonalization, the undecidability of the halting problem, Post's characterization of decidable sets, Kleene's second recursion theorem, and Rice's theorem on semantic program properties---form the foundation of theoretical computer science and mathematical logic \cite{rogers1967,soare1987,sipser2013,cutland1980}. Formalizing these results in a proof assistant requires careful management of two orthogonal layers: the high-level axiomatic theory of acceptable programming systems (which isolates the exact closure properties driving diagonalization, dovetailing, and reductions), and a concrete model of computation (which proves the axioms jointly consistent and inhabited without adding unverified assumptions).

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{HaltingRice.lean}, namespace \texttt{HaltingRice}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---no Mathlib, no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 41 declarations are archived in \texttt{anc/verification.log}.

\section{Diagonalization, Lawvere's Theorem, and Division-Free Pairing}

Section~1 of \texttt{HaltingRice.lean} isolates the pure logical core of diagonalization before introducing any model of computation.

\begin{theorem}[Cantor, Lawvere, and Russell]
\leavevmode
\begin{enumerate}
\item For any type $\alpha$ and $f : \alpha \to \alpha \to \mathrm{Bool}$, there exists $g : \alpha \to \mathrm{Bool}$ with $f(a) \neq g$ for all $a \in \alpha$ (\texttt{cantor\_no\_surjection}); in particular, no enumeration covers $\mathbb{N} \to \mathrm{Bool}$ (\texttt{cantor\_nat\_bool\_uncountable}).
\item For any $E : \mathbb{N} \to \mathbb{N} \to \mathbb{N}$, there exists $g : \mathbb{N} \to \mathbb{N}$ with $E(n) \neq g$ for all $n \in \mathbb{N}$ (\texttt{diagonal\_total\_nat}).
\item \textbf{Lawvere's Fixed-Point Theorem:} If $f : \alpha \to \alpha \to \beta$ is surjective, then every $h : \beta \to \beta$ has a fixed point $b \in \beta$ with $h(b) = b$ (\texttt{lawvere\_fixed\_point}). Consequently, any fixed-point-free $h : \beta \to \beta$ rules out surjections $\alpha \to (\alpha \to \beta)$ (\texttt{no\_surjection\_of\_fixed\_point\_free}).
\item For any binary relation $\mathrm{mem} : \alpha \to \alpha \to \mathrm{Prop}$, there exists $S : \alpha \to \mathrm{Prop}$ such that no $a \in \alpha$ satisfies $\forall x,\; \mathrm{mem}(a, x) \leftrightarrow S(x)$ (\texttt{russell\_no\_universal\_set}).
\end{enumerate}
\end{theorem}
Notice that \texttt{lawvere\_fixed\_point} and \texttt{no\_surjection\_of\_fixed\_point\_free} require zero Lean axioms, while \texttt{cantor\_no\_surjection} and \texttt{cantor\_nat\_bool\_uncountable} require only \texttt{propext}.

Section~2 develops pairing and base-4 arithmetic purely by primitive recursion so that every helper compiles directly to Kleene's partial recursive codes without invoking general division:
\[
\mathrm{tri}(n) = \sum_{k=0}^{n} k, \qquad \mathrm{cpair}(a, b) = \mathrm{tri}(a + b) + b.
\]
The inverse \texttt{unpair} walks diagonally across triangular layers via a single primitive recursion, yielding projections \texttt{cfst} and \texttt{csnd} with proved bijection laws (\texttt{unpair\_cpair}, \texttt{cpair\_unpair}, \texttt{cfst\_cpair}, \texttt{csnd\_cpair}, \texttt{cpair\_cfst\_csnd}, \texttt{cpair\_inj}) and monotonicity bounds (\texttt{cfst\_le}, \texttt{csnd\_le}, \texttt{le\_cpair\_left}, \texttt{le\_cpair\_right}). Similarly, \texttt{divMod4} computes quotient \texttt{div4} and remainder \texttt{mod4} modulo~$4$ by primitive recursion (\texttt{divMod4\_spec}, \texttt{divMod4\_eq}).

\section{Abstract Step-Indexed Computability Models}

In Section~3, we define a structure \texttt{CompModel} abstracting an acceptable programming system over $\mathbb{N}$:
\begin{itemize}
\item A step-bounded interpreter $\mathrm{run} : \mathbb{N} \to \mathbb{N} \to \mathbb{N} \to \mathrm{Option}\,\mathbb{N}$ satisfying step monotonicity (\texttt{run\_mono}): if $s_1 \le s_2$ and $\mathrm{run}(s_1, e, x) = \mathrm{some}\,y$, then $\mathrm{run}(s_2, e, x) = \mathrm{some}\,y$.
\item A total specialization operator $\mathrm{smn} : \mathbb{N} \to \mathbb{N} \to \mathbb{N}$ satisfying the $s$-$m$-$n$ equivalence (\texttt{smn\_spec}) and itself computed by a program (\texttt{smn\_prog}).
\item A universal interpreter program (\texttt{univ\_prog}) and a total program computing the step-bounded evaluation status (\texttt{run\_prog}): $0$ if still running, or $y + 1$ if halted with output $y$.
\item Basic programs and closure combinators: constants (\texttt{const\_prog}), identity (\texttt{id\_prog}), projections (\texttt{fst\_prog}, \texttt{snd\_prog}), pairing (\texttt{pair\_prog}), composition (\texttt{comp\_prog}), lazy conditional (\texttt{cond\_prog}), and unbounded minimization (\texttt{rfind\_prog}).
\end{itemize}

From these axioms we define big-step evaluation $\mathrm{Eval}(e, x, y) \iff \exists s,\; \mathrm{run}(s, e, x) = \mathrm{some}\,y$, halting $\mathrm{Halts}(e, x) \iff \exists y,\; \mathrm{Eval}(e, x, y)$, extensional equivalence $\mathrm{ExtEq}(e_1, e_2) \iff \forall x\,y,\; \mathrm{Eval}(e_1, x, y) \leftrightarrow \mathrm{Eval}(e_2, x, y)$, total computability (\texttt{CompTotal}), decidability (\texttt{Decidable}), semi-decidability (\texttt{SemiDecidable}), co-semi-decidability (\texttt{CoSemiDecidable}), and many-one reducibility (\texttt{ManyOne}, \texttt{ManyOneEquiv}). We define the self-halting set $K(e) := \mathrm{Halts}(e, e)$ and the general halting set $H(p) := \mathrm{Halts}(\mathrm{cfst}(p), \mathrm{csnd}(p))$.

Determinism (\texttt{eval\_det}) follows immediately from \texttt{run\_mono} using $\max(s_1, s_2)$. We construct a nowhere-halting program $e_{\mathrm{div}}$ by minimizing a constant-$1$ program (\texttt{exists\_diverge}), halting detectors for zero and nonzero outputs (\texttt{exists\_halt\_iff\_zero}, \texttt{exists\_halt\_iff\_nonzero}), and the key dovetailing combinator:

\begin{lemma}[Dovetailing]
For any two programs $e_1, e_2$, there exists a program $d$ (\texttt{exists\_dovetail}) such that: (i) if $e_1$ or $e_2$ halts on $x$, then $d$ halts on $x$; (ii) every output of $d$ is $0$ or $1$; (iii) if $\mathrm{Eval}(d, x, 1)$ then $\mathrm{Halts}(e_1, x)$; and (iv) if $\mathrm{Eval}(d, x, 0)$ then $\mathrm{Halts}(e_2, x)$.
\end{lemma}
\begin{proof}
Using \texttt{run\_prog} (\texttt{exists\_run\_status}), we build a total predicate checking whether at least one of $\mathrm{run}(s, e_1, x)$ or $\mathrm{run}(s, e_2, x)$ has terminated at step $s$, and apply \texttt{rfind\_prog} to find the least such step $s_0$. Inspecting whether $e_1$ halted by step $s_0$ outputs $1$ if so and $0$ otherwise (in which case $e_2$ must have halted by step $s_0$).
\end{proof}

\section{Halting Problem, Reducibility, and Post's Theorem}

Sections~4--6 establish the foundational undecidability and hierarchy theorems inside any \texttt{CompModel} $M$.

\begin{theorem}[Halting Problem and Many-One Equivalence]
\leavevmode
\begin{enumerate}
\item $K$ is undecidable (\texttt{K\_undecidable}) and semi-decidable (\texttt{K\_semiDecidable}).
\item $H$ is semi-decidable (\texttt{H\_semiDecidable}) and undecidable (\texttt{H\_undecidable}).
\item $K \equiv_m H$ (\texttt{K\_equiv\_H}): $K \le_m H$ via $x \mapsto \mathrm{cpair}(x, x)$ (\texttt{K\_manyOne\_H}), and $H \le_m K$ via $s$-$m$-$n$ specialization of the universal interpreter (\texttt{H\_manyOne\_K}).
\end{enumerate}
\end{theorem}

We verify reflexivity, transitivity, and complementation of $\le_m$ (\texttt{manyOne\_refl}, \texttt{manyOne\_trans}, \texttt{manyOne\_compl}), backward transfer of decidability, semi-decidability, and co-semi-decidability along $\le_m$, and Boolean closure properties: decidable sets are closed under complement, union, and intersection (\texttt{decidable\_compl}, \texttt{decidable\_union}, \texttt{decidable\_inter}), and semi-decidable sets are closed under union via dovetailing (\texttt{semiDecidable\_union}) and under intersection via pairing (\texttt{semiDecidable\_inter}, using zero Lean axioms).

\begin{theorem}[Post's Theorem and Hierarchy Strictness]
For every predicate $S : \mathbb{N} \to \mathrm{Prop}$:
\begin{enumerate}
\item $S$ is decidable if and only if $S$ is both semi-decidable and co-semi-decidable (\texttt{post\_theorem}).
\item Neither $K^c$ nor $H^c$ is semi-decidable (\texttt{K\_compl\_not\_semiDecidable}, \texttt{H\_compl\_not\_semiDecidable}).
\item There exists a semi-decidable predicate that is not decidable (witnessed by $K$, \texttt{exists\_semiDecidable\_not\_decidable}), and a co-semi-decidable predicate that is not semi-decidable (witnessed by $K^c$, \texttt{exists\_coSemiDecidable\_not\_semiDecidable}).
\end{enumerate}
\end{theorem}

\section{Kleene's Recursion Theorem and Rice's Theorem}

Section~7 formalizes Kleene's second recursion theorem and its immediate fixed-point consequences.

\begin{theorem}[Kleene's Second Recursion Theorem]
For every total computable index transformation $f : \mathbb{N} \to \mathbb{N}$, there exists an index $e \in \mathbb{N}$ such that $\mathrm{ExtEq}(e, f(e))$ (\texttt{kleene\_recursion\_theorem}).
\end{theorem}
\begin{proof}
Using \texttt{smn\_prog}, \texttt{univ\_prog}, pairing, and composition, construct a program $d$ which on input $\mathrm{cpair}(u, x)$ computes $v := \mathrm{smn}(u, u)$, then $w := f(v)$, and then simulates $w$ on $x$ via the universal interpreter. Setting $e := \mathrm{smn}(d, d)$ yields $\mathrm{Eval}(e, x, y) \iff \mathrm{Eval}(d, \mathrm{cpair}(d, x), y) \iff \mathrm{Eval}(f(e), x, y)$.
\end{proof}

As corollaries, we prove the existence of a self-printing program (quine) outputting its own index on every input (\texttt{quine\_exists}), and an alternative proof of the undecidability of $K$ via Kleene's fixed-point theorem (\texttt{K\_undecidable\_via\_kleene}).

Section~8 establishes Rice's theorem \cite{rice1953} in both reduction and fixed-point forms, along with its sharp one-sided semi-decidability strengthenings. A property $P : \mathbb{N} \to \mathrm{Prop}$ is \emph{extensional} (\texttt{Extensional}) if $\mathrm{ExtEq}(e_1, e_2) \implies (P(e_1) \leftrightarrow P(e_2))$, and \emph{nontrivial} (\texttt{Nontrivial}) if both $P$ and $\neg P$ are inhabited.

\begin{theorem}[Rice's Theorem and Strong Reduction Forms]
Let $P : \mathbb{N} \to \mathrm{Prop}$ be extensional, and let $e_{\mathrm{div}}$ be an always-diverging program.
\begin{enumerate}
\item If $\neg P(e_{\mathrm{div}})$ and $P(e_1)$, then $K \le_m P$ (\texttt{rice\_reduction\_K}), and hence $P$ is not co-semi-decidable (\texttt{rice\_not\_coSemiDecidable\_of\_not\_div}).
\item If $P(e_{\mathrm{div}})$ and $\neg P(e_1)$, then $K^c \le_m P$ (\texttt{rice\_reduction\_K\_compl}), and hence $P$ is not semi-decidable (\texttt{rice\_not\_semiDecidable\_of\_div}).
\item Every nontrivial extensional property $P$ is undecidable (\texttt{rice\_theorem}, and independently via Kleene's recursion theorem in \texttt{rice\_theorem\_via\_kleene}).
\end{enumerate}
\end{theorem}

We instantiate Rice's theorem on seven concrete semantic properties of partial computable functions:
\begin{itemize}
\item Empty domain $\forall x,\; \neg \mathrm{Halts}(e, x)$: undecidable (\texttt{empty\_dom\_undecidable}) and not even semi-decidable (\texttt{empty\_dom\_not\_semiDecidable}).
\item Nonempty domain $\exists x,\; \mathrm{Halts}(e, x)$: undecidable (\texttt{nonempty\_dom\_undecidable}).
\item Totality $\forall x,\; \mathrm{Halts}(e, x)$: undecidable (\texttt{total\_undecidable}).
\item Halting on a fixed input $a$: undecidable (\texttt{halts\_at\_undecidable}).
\item Extensional equivalence to any fixed program $e_0$: undecidable (\texttt{equiv\_func\_undecidable}).
\item Computing a constant total function $\exists c,\; \forall x,\; \mathrm{Eval}(e, x, c)$: undecidable (\texttt{const\_func\_undecidable}).
\item Finite domain $\exists N,\; \forall x \ge N,\; \neg \mathrm{Halts}(e, x)$: undecidable (\texttt{finite\_dom\_undecidable}).
\end{itemize}

\section{Concrete Universal Kleene \texttt{Code} Model (Non-Vacuity)}

To prove that the axioms of \texttt{CompModel} are jointly consistent and inhabited without any custom axioms, Section~9 constructs an explicit model \texttt{codeModel : CompModel} based on Kleene's $\mu$-recursive syntax tree \texttt{Code}:
\[
\texttt{Code} ::= \mathrm{zero} \mid \mathrm{succ} \mid \mathrm{left} \mid \mathrm{right} \mid \mathrm{pair}(f, g) \mid \mathrm{comp}(f, g) \mid \mathrm{prec}(f, g) \mid \mathrm{rfind}(f).
\]
Using our division-free pairing and base-4 arithmetic, we define a bijective Goedel encoding \texttt{Code.encode} $: \texttt{Code} \to \mathbb{N}$ and total inverse \texttt{Code.decode} $: \mathbb{N} \to \texttt{Code}$, proving \texttt{decode\_encode} and \texttt{encode\_decode}.

Big-step semantics are given as a mutually inductive pair \texttt{EvalCode} and \texttt{EvalRfind} (strictly positive with no nested datatypes). Determinism (\texttt{evalCode\_det}, \texttt{evalRfind\_det}) and the minimization characterization (\texttt{evalRfind\_to\_min}, \texttt{evalRfind\_of\_min}) are proved via the kernel-generated recursors \texttt{EvalCode.rec} and \texttt{EvalRfind.rec}.

We then encode continuation-machine states and stack frames as natural numbers (\texttt{lcons}, \texttt{lhead}, \texttt{ltail}, \texttt{stEval}, \texttt{stRet}, \texttt{stDone}, and five frame constructors), define a single small-step transition \texttt{mstep} purely in terms of \texttt{cfst}, \texttt{csnd}, \texttt{cpair}, \texttt{div4}, \texttt{mod4}, addition, subtraction, and equality tests, and define the step-bounded interpreter
\[
\mathrm{codeRun}(s, e, x) := \text{if } \mathrm{cfst}(\mathrm{iterSteps}(s, \mathrm{stEval}(e, x, 0))) = 2 \text{ then } \mathrm{some}(\mathrm{csnd}(\cdots)) \text{ else } \mathrm{none}.
\]
Both directions of equivalence between big-step \texttt{EvalCode} and step-bounded \texttt{codeRun} are machine-checked: completeness (\texttt{evalCode\_to\_steps}) via \texttt{EvalCode.rec} with a strengthened primitive-recursion loop invariant, and soundness (\texttt{steps\_to\_evalCode\_aux}) via strong induction on the step budget $s$, yielding:

\begin{theorem}[Adequacy and Concrete Instantiation]
\leavevmode
\begin{enumerate}
\item For all $e, x, y \in \mathbb{N}$, $\mathrm{EvalCode}(\mathrm{Code.decode}(e), x, y) \iff \exists s,\; \mathrm{codeRun}(s, e, x) = \mathrm{some}\,y$ (\texttt{evalCode\_iff\_codeRun}).
\item \texttt{mstep}, \texttt{iterSteps}, the \texttt{codeRun} status function, constant-code synthesis \texttt{constCodeNum}, and the specialization operator \texttt{codeSmn} are all computable by total Kleene codes (\texttt{tc\_mstep}, \texttt{tc\_iterSteps}, \texttt{tc\_codeRun\_status}, \texttt{tc\_constCodeNum}, \texttt{tc\_codeSmn}).
\item There exists a universal code $u : \texttt{Code}$ satisfying $\mathrm{EvalCode}(u, \mathrm{cpair}(e, x), y) \iff \mathrm{EvalCode}(\mathrm{Code.decode}(e), x, y)$ (\texttt{exists\_univCode}).
\item \texttt{codeModel : CompModel} satisfies all axioms of \texttt{CompModel}, yielding unconditional halting undecidability (\texttt{codeModel\_K\_undecidable}), Post's theorem (\texttt{codeModel\_post\_theorem}), and Rice's theorem (\texttt{codeModel\_rice\_theorem}) for Kleene $\mu$-recursive codes.
\end{enumerate}
\end{theorem}

\section{Lean 4 Verification and Axiom Audit}

All definitions and theorems in \texttt{HaltingRice.lean} (2{,}625 lines, 111{,}168 bytes) compile under Lean~4.37.1 with zero imports, exit code~0, zero errors, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Across the 41 declarations audited via \texttt{\#print axioms} in \texttt{anc/verification.log}:
\begin{itemize}
\item \textbf{3 declarations} depend on \textbf{no axioms}: \texttt{lawvere\_fixed\_point}, \texttt{no\_surjection\_of\_fixed\_point\_free}, and \texttt{CompModel.semiDecidable\_inter}.
\item \textbf{4 declarations} depend only on \texttt{propext}: \texttt{cantor\_no\_surjection}, \texttt{cantor\_nat\_bool\_uncountable}, \texttt{CompModel.eval\_det}, and \texttt{CompModel.K\_semiDecidable}.
\item \textbf{34 declarations} depend on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{itemize}
Table~\ref{tab:axioms} lists all 41 audited declarations verbatim as recorded in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration (under \texttt{HaltingRice}) & Verified Axioms \\
\midrule
\texttt{lawvere\_fixed\_point} & (none) \\
\texttt{no\_surjection\_of\_fixed\_point\_free} & (none) \\
\texttt{CompModel.semiDecidable\_inter} & (none) \\
\texttt{cantor\_no\_surjection} & \texttt{propext} \\
\texttt{cantor\_nat\_bool\_uncountable} & \texttt{propext} \\
\texttt{CompModel.eval\_det} & \texttt{propext} \\
\texttt{CompModel.K\_semiDecidable} & \texttt{propext} \\
\texttt{diagonal\_total\_nat} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{unpair\_cpair} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{cpair\_cfst\_csnd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.exists\_dovetail} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.K\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.H\_semiDecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.K\_equiv\_H} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.H\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.semiDecidable\_union} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.post\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.K\_compl\_not\_semiDecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.H\_compl\_not\_semiDecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.exists\_semiDecidable\_not\_decidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.exists\_coSemiDecidable\_not\_semiDecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.kleene\_recursion\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.quine\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.K\_undecidable\_via\_kleene} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.rice\_reduction\_K} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.rice\_reduction\_K\_compl} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.rice\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.rice\_theorem\_via\_kleene} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.rice\_not\_semiDecidable\_of\_div} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.rice\_not\_coSemiDecidable\_of\_not\_div} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.empty\_dom\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.empty\_dom\_not\_semiDecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.total\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.halts\_at\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.equiv\_func\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{CompModel.finite\_dom\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{encode\_decode} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{evalCode\_iff\_codeRun} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{codeModel\_K\_undecidable} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{codeModel\_post\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{codeModel\_rice\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 41 checked declarations in \texttt{HaltingRice.lean} (3 none, 4 \texttt{propext}, 34 \texttt{propext, Classical.choice, Quot.sound}; full transcript in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human authorship is claimed.

\end{document}